\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Throttling numbers of a graph and of its orientations}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\thr}{th}
\DeclareMathOperator{\pt}{pt}
\DeclareMathOperator{\OTI}{OTI}
\newcommand{\file}[1]{\texttt{#1}}

\title[Throttling numbers of orientations]{Throttling numbers of a graph and of its orientations}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Some vertices of an oriented graph are blue at the start. In every time step each blue vertex with exactly one white
out-neighbor makes this neighbor blue. The throttling number is the least sum of the number of blue vertices at the start
and the number of steps until all vertices are blue. For an undirected graph one takes neighbors instead of out-neighbors.
Cairncross, Carlson, Hollander, Kitchen, Lopez and Zhuang studied the throttling numbers of all orientations of a graph and
left a conjecture and two questions. The conjecture says that the orientation of a path with alternating arcs has the
largest throttling number among all orientations of the path. It was proved by Wang in December 2026. We answer the two
questions. For every bipartite graph the orientation from one part to the other has the largest throttling number, which
contains the statement on paths. The proof lets time run backwards on the edges that are turned around. The throttling number of a graph itself is the throttling number of one of its orientations if the
graph is $3$-colorable, but not in general: for two disjoint copies of $K_4$ it is $7$, and no orientation has more than
$6$. There is a connected example with $9$ vertices, and the difference can be arbitrarily large.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Throttling}

All graphs are finite, without loops and multiple edges. An \emph{orientation} of a graph $G$ replaces every edge $uv$ by one
of the arcs $u\to v$ and $v\to u$. Let $O$ be an orientation of $G$. Color some vertices blue and the others white. If a
blue vertex $u$ has exactly one white out-neighbor $w$, then $u$ \emph{forces} $w$, which means that $w$ becomes blue in the next
time step. In every step all possible forces are carried out. (One could also leave some of them out, but this never makes
the process faster.) A set $B$ of vertices is a \emph{zero forcing set} of $O$ if all vertices become blue when exactly the
vertices of $B$ are blue at the start. The number of steps that are needed is the \emph{propagation time} $\pt(O;B)$, and
\[
  \thr(O)=\min_B\bigl(|B|+\pt(O;B)\bigr)
\]
is the \emph{throttling number} of $O$, where $B$ runs through all zero forcing sets. The set of all vertices is one of
them, with propagation time $0$, so $\thr(O)$ is at most the number of vertices. For the undirected graph $G$ the numbers
$\pt(G;B)$ and $\thr(G)$ are defined in the same way with neighbors instead of out-neighbors. Butler and Young \cite{BY}
introduced throttling as the best balance between a small set and a short time.

\subsection{Three questions}

Cairncross, Carlson, Hollander, Kitchen, Lopez and Zhuang \cite{CCHKLZ} studied the numbers $\thr(O)$ for all orientations $O$ of
a graph $G$. If one arc is turned around, then the throttling number changes by at most $1$, and if all arcs are turned around,
it does not change \cite[Corollary 2.9, Theorem 2.13]{CCHKLZ}. They concluded that the numbers $\thr(O)$ are all integers of an
interval \cite[Corollary~3.3]{CCHKLZ}, the \emph{orientation throttling interval}
\[
  \OTI(G)=[m(G),M(G)],
\]
and they showed that $m(G)\le\thr(G)$ \cite[Proposition~3.4]{CCHKLZ}. An orientation of the path $P_n$ with $n$ vertices is called an
\emph{alternating path} $\vec P_n$ if every vertex is a source or a sink. (For odd $n$ there are two of them. Each one is the other
one with all arcs turned around.) They made the following conjecture, which they had checked with a computer for $n\le14$, and
they asked two questions.

\begin{conjecture}[{\cite[Conjecture 4.11]{CCHKLZ}}]\label{conj:path}
Suppose $n$ is a positive integer and $\vec P_n$ is an alternating path. Then, $\thr(\vec P_n)=\max(\OTI(P_n))$.
\end{conjecture}

\begin{question}[{\cite[Section 5]{CCHKLZ}}]\label{q:bipartite}
``[I]s it true that for any bipartite graph, the upper bound of that graph's OTI is achieved when every vertex is
either a source or a sink?''
\end{question}

\begin{question}[{\cite[Section 3]{CCHKLZ}}]\label{q:own}
``[I]s it true that for a graph $G$, there always exists some orientation $\vec G$ such that $\thr(\vec G)=\thr(G)$?''
\end{question}

The answer to the last question is yes if $\thr(G)\le\alpha(G)+1$, where $\alpha(G)$ is the largest size of an independent set
\cite[Corollary~3.5]{CCHKLZ}. That the other case remains to be settled is said again in \cite[Section~5]{CCHKLZ}.

\subsection{Results}

\begin{theorem}\label{thm:bipartite}
Let $G$ be a bipartite graph with parts $X$ and $Y$, let $D$ be the orientation of $G$ in which all arcs go from $X$ to $Y$, and
let $O$ be any orientation of $G$. For every zero forcing set $B$ of $D$ there is a zero forcing set $B'$ of $O$ with $|B'|=|B|$
and $\pt(O;B')\le\pt(D;B)$. In particular, $\thr(O)\le\thr(D)$.
\end{theorem}

If every vertex of an orientation is a source or a sink, then all arcs go from the set $X$ of the sources to the set $Y$ of
the other vertices, and the theorem applies. So the answer to Question~\ref{q:bipartite} is yes, and
Conjecture~\ref{conj:path} is true. The conjecture was proved first by Wang \cite{Wang}, on 3 December 2026, also by
reversing the time on a part of the path, together with a proof that was checked with the program Lean. We found
Theorem~\ref{thm:bipartite} without knowing this. The throttling number of the alternating path is known
\cite[Proposition 4.4, Theorem 4.10]{CCHKLZ}. In one formula for all $n$ we get
\begin{equation}\label{eq:Mpath}
  M(P_n)=\Bigl\lceil\frac n2+\sqrt{n+1}\,\Bigr\rceil-1 .
\end{equation}
We give a short proof in Section~\ref{sec:path}. Since $m(P_n)=\lceil2\sqrt n-1\rceil$ \cite[Remark~3.8]{CCHKLZ}, the orientation
throttling intervals of all paths are known now.

One case of Theorem~\ref{thm:bipartite} is older. If $O$ is $D$ with all arcs turned around, then the vertices of $D$ that force
nothing are a zero forcing set of $O$, and the forces run backwards in the same time. This holds for all digraphs and goes back to
Berliner and others \cite[Corollary 2.4]{BBBCHKLWY}, quoted from \cite[Lemma 2.10, Theorem 2.13]{CCHKLZ}. Our proof does the same only on the
edges that are turned around.

\begin{theorem}\label{thm:three}
Let $G$ be a graph whose vertices can be colored with three colors such that neighbors have different colors. Then $G$ has an
orientation $O$ with $\thr(O)=\thr(G)$.
\end{theorem}

\begin{theorem}\label{thm:K4}
\begin{enumerate}
\item[(a)] Let $G$ be the union of $k\ge2$ disjoint copies of $K_4$. Then $\thr(G)=3k+1$, and $\thr(O)\le2k+2$ for every
orientation $O$ of $G$.
\item[(b)] Let $H$ be the connected graph with $9$ vertices in Figure~\ref{fig:H}. Then $\thr(H)=8$, and $\thr(O)\le7$ for every
orientation $O$ of $H$.
\end{enumerate}
\end{theorem}

So the answer to Question~\ref{q:own} is yes for all $3$-colorable graphs and no in general. The graphs in
Theorem~\ref{thm:K4} are planar and $4$-colorable.

The first version of this paper was made public on 25 December 2026. Soon after that two preprints of He appeared. The first one
\cite{HeA}, of 26 December, also answers Question~\ref{q:bipartite} with yes, and it shows this for every bound on the time. The second one
\cite{HeB}, of 27 December, also answers Question~\ref{q:own} with no: if all vertices of a complete graph are joined to all vertices of
$r\ge2$ disjoint copies of $K_4$, then the throttling number of this graph is larger than those of all its orientations by at least $r-1$.

\section{Bipartite graphs}\label{sec:bipartite}

\begin{proof}[Proof of Theorem~\ref{thm:bipartite}]
Let $V$ be the set of all vertices and $T=\pt(D;B)$. In $D$ nothing can force a vertex of $X$, because it has no in-neighbors. So
$X\subseteq B$, and the set $W=V\setminus B$ of the vertices that are white at the start is contained in $Y$. For every $w\in W$ we
choose a vertex $x(w)\in X$ that forces $w$ in $D$, and we let $t(w)\in\{1,\dots,T\}$ be the time step in which this happens. No
vertex forces twice. So the edges $x(w)w$ with $w\in W$ have no vertices in common. Let $N$ be the set of these edges. When $x(w)$
forces $w$, all other out-neighbors of $x(w)$ are blue. Hence
\begin{equation}\label{eq:star}
  \text{if $w,w'\in W$ are different and $x(w)$ is adjacent to $w'$, then $t(w')<t(w)$.}
\end{equation}

Now we look at $O$. Every edge $e\in N$ has a head and a tail in $O$. Let $W'$ be the set of the heads of all $e\in N$, and
$B'=V\setminus W'$. The edges of $N$ are disjoint, so $|W'|=|W|$ and $|B'|=|B|$, and the tails of the edges of $N$ belong
to $B'$. For $e=x(w)w$ we put
\[
  t'(e)=\begin{cases}t(w)&\text{if $e$ has the direction $x(w)\to w$ in $O$, as in $D$,}\\
  T+1-t(w)&\text{if $e$ has the direction $w\to x(w)$ in $O$.}\end{cases}
\]
In both cases $1\le t'(e)\le T$. Let the vertices of $B'$ be blue at the start. We show by induction on $t'(e)$ that the head of $e$
is blue in $O$ after $t'(e)$ steps. Then all vertices are blue after $T$ steps, and the theorem is proved.

Let $e=x(w)w$, and suppose first that $x(w)\to w$ in $O$. The tail $x(w)$ is blue. Let $v\ne w$ be another out-neighbor of $x(w)$
that is not in $B'$. It is in $Y$ and it is the head of an edge $f\in N$. So $v\in W$, $f=x(v)v$, and $f$ has the same direction as
in $D$. By \eqref{eq:star} we have $t'(f)=t(v)<t(w)=t'(e)$, and by induction $v$ is blue after $t'(e)-1$ steps. Therefore, after
$t'(e)-1$ steps no out-neighbor of $x(w)$ except possibly $w$ is white, and $w$ is blue one step later.

Suppose now that $w\to x(w)$ in $O$. The tail $w$ is blue. Let $v\ne x(w)$ be another out-neighbor of $w$ that is not in $B'$. It is in
$X$ and it is the head of an edge $f\in N$. So $v=x(w'')$ and $f=x(w'')w''$ for some $w''\in W$ with $w''\ne w$, and $f$ is turned
around, too. The vertex $x(w'')$ is adjacent to $w$. By \eqref{eq:star} we have $t(w)<t(w'')$. Hence
\[
  t'(f)=T+1-t(w'')<T+1-t(w)=t'(e),
\]
and by induction $v$ is blue after $t'(e)-1$ steps. So $x(w)$ is blue after $t'(e)$ steps.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[xscale=0.98,yscale=1.05,>=stealth,
  b/.style={circle,draw,fill=blue!30,inner sep=0pt,minimum size=16pt},
  w/.style={circle,draw,fill=white,inner sep=0pt,minimum size=16pt}]
  \begin{scope}
    \node at (-1.2,0.6) {$D$};
    \foreach \i in {1,...,5} \node[b] (x\i) at (2*\i-2,1.2) {\small$x_\i$};
    \foreach \i in {1,2,4,5} \node[w] (y\i) at (2*\i-1,0) {\small$y_\i$};
    \node[b] (y3) at (5,0) {\small$y_3$};
    \draw[->,very thick] (x1)--(y1);
    \draw[->] (x2)--(y1);
    \draw[->] (x2)--(y2);
    \draw[->,very thick] (x3)--(y2);
    \draw[->] (x3)--(y3);
    \draw[->] (x4)--(y3);
    \draw[->,very thick] (x4)--(y4);
    \draw[->] (x5)--(y4);
    \draw[->,very thick] (x5)--(y5);
    \node at (1,-0.5) {\small$1$};
    \node at (3,-0.5) {\small$1$};
    \node at (7,-0.5) {\small$1$};
    \node at (9,-0.5) {\small$2$};
  \end{scope}
  \begin{scope}[yshift=-3cm]
    \node at (-1.2,0.6) {$O$};
    \foreach \i in {1,2,3} \node[b] (x\i) at (2*\i-2,1.2) {\small$x_\i$};
    \foreach \i in {4,5} \node[w] (x\i) at (2*\i-2,1.2) {\small$x_\i$};
    \foreach \i in {1,2} \node[w] (y\i) at (2*\i-1,0) {\small$y_\i$};
    \foreach \i in {3,4,5} \node[b] (y\i) at (2*\i-1,0) {\small$y_\i$};
    \draw[->,very thick] (x1)--(y1);
    \draw[->] (x2)--(y1);
    \draw[->] (x2)--(y2);
    \draw[->,very thick] (x3)--(y2);
    \draw[->] (x3)--(y3);
    \draw[->] (x4)--(y3);
    \draw[->,very thick] (y4)--(x4);
    \draw[->] (y4)--(x5);
    \draw[->,very thick] (y5)--(x5);
    \node at (1,-0.5) {\small$1$};
    \node at (3,-0.5) {\small$1$};
    \node at (6,1.7) {\small$2$};
    \node at (8,1.7) {\small$1$};
  \end{scope}
\end{tikzpicture}
\caption{Above: the alternating path with $10$ vertices as the orientation $D$ from $X$ to $Y$, and a zero forcing set $B$ with
$6$ vertices (dark) and propagation time $T=2$. The thick arcs force, and the numbers are the time steps. Below: an orientation
$O$ in which three arcs are turned around, and the set $B'$ of the proof. On the thick edges that are turned around, the step
$t$ becomes $T+1-t$.}
\label{fig:proof}
\end{figure}

Figure~\ref{fig:proof} shows an example. If the arcs that are turned around have no vertices in common, then $\thr(O)\le\thr(D)$
follows from \cite[Proposition~4.12]{CCHKLZ}, where one arc from a source to a sink is turned around. The set $B$ in the
picture is optimal: by \eqref{eq:Mpath} we have $\thr(D)=8$.

\begin{remark}\label{rem:number}
Since $|B'|=|B|$, the theorem also holds for other ways to weigh the number of vertices against the time. If the time does
not matter, it says that $D$ has the largest zero forcing number, that is, the largest minimum size of a zero forcing set, among
all orientations of $G$. The maximum of the zero forcing numbers of all orientations was studied by Caro, Davila and Pepper
\cite{CDP}. For trees it is the independence number \cite[Theorem~3.21]{CDP}.
\end{remark}

\begin{remark}\label{rem:matching}
The number $M(G)=\thr(D)$ can be described without the process. Let $N$ be a matching in $G$. For different edges $xy$ and $x'y'$ of $N$
with $x,x'\in X$ we require that $x'y'$ comes before $xy$ if $x$ is adjacent to $y'$. If these conditions contradict each other,
we skip $N$. Otherwise let $h(N)$ be the largest number of edges of $N$ in a row in which every edge has to come before the
next one. If all vertices except those in $Y$ that are covered by $N$ are blue at the start, then all are blue after at most
$h(N)$ steps, because $y$ is blue after $i$ steps if at most $i$ edges are in a row that ends with $xy$. Conversely, for the
matching $N$ in the proof above \eqref{eq:star} gives $h(N)\le T$. So for a bipartite graph with $n$ vertices
\[
  M(G)=n-\max_N\bigl(|N|-h(N)\bigr).
\]
If $X$ and $Y$ are exchanged, all conditions are reversed and $h(N)$ stays the same.
\end{remark}

\section{Paths and even cycles}\label{sec:path}

\begin{proposition}\label{prop:path}
Let $n\ge1$, $T\ge0$ and $b\le n$ be integers. The alternating path $\vec P_n$ has a zero forcing set $B$ with $|B|=b$ and
$\pt(\vec P_n;B)\le T$ if and only if the number $u=2b-n+1$ is positive and $u(2T+1)\ge n+1$.
\end{proposition}

\begin{proof}
Let $k$ be the number of sinks and $e\in\{0,1,2\}$ the number of ends of the path that are sources. (For $n=1$ we put $k=0$ and
$e=2$.) Sources and sinks alternate, so there are $k+e-1$ sources and $n=2k+e-1$. A zero forcing set contains all sources. Let it
contain $y$ sinks, too. Then its size is $b=k+e-1+y$, and $u=2b-n+1=2y+e$.

The blue sinks cut the row of all sinks into $y+1$ intervals of white sinks, some of which may be empty. An interval is
bounded on each side by a blue sink or by an end of the path. We call such a border active if it is a blue sink or an end
that is a source. There are $2y+e=u$ active borders. A source forces one of its out-neighbors as soon as the other one is
blue or if there is no other one. So in every step the white sink next to each active border becomes blue, and nothing else
happens. Therefore an interval is blue after $T$ steps if and only if its length is at most $T$ times the number of its active
borders. For given $y$ the blue sinks can be chosen such that this holds for all intervals if and only if $k-y\le uT$. Since
$2(k-y)=(n+1-e)-(u-e)=n+1-u$, this is the condition $u(2T+1)\ge n+1$.

It remains to see which numbers $b$ occur. We have $u\equiv n+1\equiv e\pmod 2$. So if $u$ is positive, then $u\ge e$, and
$y=(u-e)/2\ge0$ is an integer. The condition $y\le k$ means $b\le n$. Conversely $u(2T+1)\ge n+1$ needs $u>0$.
\end{proof}

\begin{corollary}\label{cor:path}
$M(P_n)=\thr(\vec P_n)=\lceil\frac n2+\sqrt{n+1}\,\rceil-1$ for all $n\ge1$.
\end{corollary}

\begin{proof}
The first equation is Theorem~\ref{thm:bipartite}. Let $b$ and $T$ be as in Proposition~\ref{prop:path} and $v=2T+1$. Then
\[
  \bigl(2(b+T)-n+2\bigr)^2=(u+v)^2\ge4uv\ge4(n+1),
\]
so $b+T\ge\frac n2+\sqrt{n+1}-1$. This shows that $\thr(\vec P_n)\ge N:=\lceil\frac n2+\sqrt{n+1}\,\rceil-1$.

For the other direction let $s=2N-n+2$. Then $s\ge2\sqrt{n+1}>2$ and $s\equiv n\pmod2$. We show that there are integers $u,v\ge1$ with
$u+v=s$, $v$ odd and $uv\ge n+1$. Then $T=(v-1)/2$ and $b=N-T$ satisfy $2b-n+1=u$, and $b\le N\le n$ because
$\sqrt{n+1}\le\frac n2+1$. So Proposition~\ref{prop:path} gives $\thr(\vec P_n)\le b+T=N$.

If $n$ is odd, then $s$ is odd. Let $v$ be the odd one and $u$ the even one of the numbers $(s-1)/2$ and $(s+1)/2$. The odd number
$s^2$ is at least $4(n+1)$, so it is at least $4(n+1)+1$, and $uv=(s^2-1)/4\ge n+1$. If $n$ is even and $s/2$ is odd, we take
$u=v=s/2$. If $n$ is even and $s/2$ is even, we take $u=s/2-1$ and $v=s/2+1$. Then $uv=s^2/4-1$. The number $s^2/4$ is even
and at least the odd number $n+1$, so it is at least $n+2$, and $uv\ge n+1$. In all cases $u,v\ge1$, because $s>2$.
\end{proof}

In \cite{CCHKLZ} the formula is given as $\frac{n-1}2+\lceil\sqrt{n+1}-\frac12\rceil$ for odd $n$ and as
$\frac n2+\lceil\sqrt{n+1}-1\rceil$ for even $n$. For $n=1,\dots,12$ the values are $1,2,3,4,4,5,6,6,7,8,8,9$.

The same argument works for a cycle $C_n$ with an even number $n$ of vertices. The orientation with alternating arcs has $n/2$
sources, and $y\ge1$ blue sinks have $u=2y=2b-n$ active borders. The condition becomes $u(2T+1)\ge n$, and one gets
$M(C_n)=\lceil\frac{n-1}2+\sqrt n\,\rceil$ for all even $n\ge4$.

\section{The throttling number of the graph itself}\label{sec:own}

\begin{proposition}\label{prop:own}
Let $O$ be an orientation of a graph $G$ in which every arc starts at a source or ends at a sink. Then every zero forcing set $B$ of
$O$ is a zero forcing set of $G$, and $\pt(G;B)\le\pt(O;B)$. Hence $\thr(G)\le\thr(O)$.
\end{proposition}

\begin{proof}
Let the vertices of $B$ be blue at the start, and let $t(v)$ be the number of steps after which $v$ is blue in $O$. We show by
induction on $t(v)$ that $v$ is blue in $G$ after $t(v)$ steps. For $t(v)=0$ this is clear. Let $t(v)\ge1$, and let $u$ be a vertex
that forces $v$ in $O$ in step $t(v)$. Then $u$ and all out-neighbors of $u$ except $v$ are blue in $O$ after $t(v)-1$ steps. By
induction they are blue in $G$ at this time. The vertex $u$ is not a sink. So if $v'$ is an in-neighbor of $u$, then the arc
$v'\to u$ starts at a source, and $v'\in B$ because nothing can force a source. Hence after $t(v)-1$ steps all neighbors of $u$ in
$G$ except possibly $v$ are blue, and $v$ is blue one step later.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Number the three colors, and let $O$ be the orientation in which every arc goes from the smaller to the larger color. A vertex
of color $1$ has no in-neighbors and a vertex of color $3$ has no out-neighbors, and every arc starts at color $1$ or ends at color
$3$. So Proposition~\ref{prop:own} gives $m(G)\le\thr(G)\le\thr(O)\le M(G)$, and by \cite[Corollary~3.3]{CCHKLZ} every integer from
$m(G)$ to $M(G)$ is the throttling
number of an orientation of $G$.
\end{proof}

Only a $3$-colorable graph has an orientation as in Proposition~\ref{prop:own}: one can take the sources, the other vertices
that are sinks, and the remaining vertices as color classes.

\begin{lemma}\label{lem:K4}
Every orientation of $K_4$ has a zero forcing set with two vertices and propagation time at most $2$.
\end{lemma}

\begin{proof}
Suppose first that a vertex $u$ has exactly one out-neighbor $p$. Let $q$ and $r$ be the two other vertices, with the arc $q\to r$
between them. If $u$ and $q$ are blue at the start, then $u$ forces $p$ in the first step. After that only $r$ can be white, and $q$
forces it.

Now suppose that no vertex has exactly one out-neighbor. The numbers of out-neighbors have the sum $6$, and the numbers $0$ and
$3$ occur at most once each. So they are $0,2,2,2$. Hence there is a sink $p$, and each of the three other vertices has one
out-neighbor among the other two of them. So these three form a directed cycle $u\to q\to r\to u$. If $u$ and $p$ are blue at the
start, then $u$ forces $q$, and after that $q$ forces $r$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,v/.style={circle,draw,fill=white,inner sep=0pt,minimum size=17pt}]
  \node[v] (a) at (2.1,0) {\small$a$};
  \node[v] (b) at (0,1.2) {\small$b$};
  \node[v] (c) at (0,-1.2) {\small$c$};
  \node[v] (d) at (0.75,0) {\small$d$};
  \node[v] (z) at (3.6,0) {\small$z$};
  \node[v] (A) at (5.1,0) {\small$a^*$};
  \node[v] (B) at (7.2,1.2) {\small$b^*$};
  \node[v] (C) at (7.2,-1.2) {\small$c^*$};
  \node[v] (E) at (6.45,0) {\small$d^*$};
  \draw (a)--(b)--(c)--(a)--(d)--(b);
  \draw (d)--(c);
  \draw (A)--(B)--(C)--(A)--(E)--(B);
  \draw (E)--(C);
  \draw (a)--(z)--(A);
\end{tikzpicture}
\caption{The graph $H$ of Theorem~\ref{thm:K4}: two copies of $K_4$ and a vertex $z$ that is joined to one vertex of each copy.}
\label{fig:H}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:K4}]
(a) For an orientation $O$ of $G$ we take a set as in Lemma~\ref{lem:K4} in every copy. This gives a zero forcing set with $2k$ vertices
and propagation time at most $2$. In the undirected graph a vertex can force a vertex of its copy only if the two other vertices
of the copy are blue. So nothing happens in a copy with fewer than three blue vertices, and a zero forcing set $B$ of $G$
contains at least three vertices of every copy. If $B$ is not the set of all $4k$ vertices, then its propagation time is at
least $1$. Hence $\thr(G)\ge\min(3k+1,4k)=3k+1$, and three vertices of every copy have the propagation time $1$.

(b) For an orientation of $H$ we take the vertex $z$ and a set as in Lemma~\ref{lem:K4} in both copies. The blue vertex $z$ does not
matter as an out-neighbor of $a$ or $a^*$. So we have a zero forcing set with $5$ vertices and propagation time at most $2$.

Now let $B$ be a zero forcing set of the undirected graph $H$ and $T=\pt(H;B)$. Let $A$ and $A^*$ be the vertex sets of the two
copies. As above, a vertex of a copy can force another vertex of the same copy only if three vertices of this copy are blue.
So if $B$ contains fewer than three vertices of a copy, then the first vertex of the copy that becomes blue later is forced by
$z$, and after this at least three vertices of the copy have to be blue. Hence $B$ contains exactly two vertices of this copy. This
can happen in one copy only, since $z$ forces at most one vertex. So
\begin{equation}\label{eq:five}
  |B\cap A|+|B\cap A^*|\ge5 .
\end{equation}
We show that $|B|+T\ge8$.

If $T=0$, then $|B|=9$. If $T\ge3$, then $|B|+T\ge8$ by \eqref{eq:five}.

Let $T=1$. If a vertex of a copy is forced by a vertex of the same copy, then it is the only white vertex of the copy.
Otherwise it is forced by $z$, and $z$ forces only one vertex. So at most one vertex of each copy becomes blue in the only step. If
$z$ becomes blue in this step, say because $a$ forces it, then the other neighbors of $a$ are blue, so $A\subseteq B$. In all cases
at most two vertices become blue. So $|B|\ge7$ and $|B|+T\ge8$.

Let $T=2$, and suppose that $|B|=5$. By \eqref{eq:five} we have $z\notin B$, and $B$ contains three vertices of one copy, say of $A$, and
two of $A^*$. As we have seen, $z$ has to force a vertex of $A^*$, and this can only be $a^*$. Before that $a^*$ is white, so $z$
has to be forced by $a$, when all vertices of $A$ are blue. One vertex of $A$ is white at the start. So $z$ is not blue before the
end of step $2$, and $a^*$ is white after step $2$. This is a contradiction. So $|B|\ge6$ and $|B|+T\ge8$.

Finally, if only $b$ and $b^*$ are white at the start, then $c$ and $c^*$ force them in the first step. Hence $\thr(H)=8$.
\end{proof}

\begin{remark}
For connected graphs the difference between $\thr(G)$ and $M(G)$ can be arbitrarily large, too. Let $G_k$ consist of $k$ copies of
$K_4$ and a vertex $z$ that is joined to one vertex of every copy. As in the proof of (b), a zero forcing set of $G_k$ has at least
three vertices in all copies except possibly one, and at least two in this one. So $\thr(G_k)\ge(3k-1)+1=3k$, while $M(G_k)\le2k+3$.
\end{remark}

\section{Programs and small graphs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files. They need no other packages and run for less than a minute
each. The program \file{verify.py} works with the definition. It checks Theorem~\ref{thm:bipartite} for all orientations of all
connected bipartite graphs with at most $7$ vertices, with the set $B'$ of the proof for every zero forcing set $B$ of $D$. It checks
\eqref{eq:Mpath} for all orientations of paths with at most $10$ vertices and for the alternating paths with at most $16$,
Proposition~\ref{prop:own} for all connected $3$-colorable graphs with at most $6$ vertices, and Theorem~\ref{thm:K4} for all $4096$
orientations of two copies of $K_4$ and all $16384$ orientations of $H$. The program \file{second\_check.py} shares no code with the
first one and does not follow the process. It uses that $B$ is a zero forcing set with propagation time at most $T$ if and
only if the vertices can be labeled with numbers from $0$ to $T$ in a certain way, with $0$ exactly on $B$. In this form it tests
the steps of the proofs for random graphs with up to $40$ vertices and the two examples again. It also tests the formula in
Remark~\ref{rem:matching}.

A third program, \file{small\_graphs.c}, was used to search among small graphs. No proof depends on it. There are $13598$ graphs with
at most $8$ vertices up to isomorphism. Exactly two of them have a larger throttling number than all their orientations: two copies
of $K_4$, and $K_4$ together with a disjoint triangle with a pendant edge. In both cases the numbers are $7$ and $6$. So every
connected example has at least $9$ vertices. Among the $261080$ connected graphs with $9$ vertices there are $30$ examples, and
the smallest number of edges is $14$, for $H$ and one other graph.

\section{Open questions}

For graphs that are not bipartite we do not know which orientation has the largest throttling number. For a complete graph one
can take an orientation without directed cycles, and $M(K_n)=n$ \cite[Theorem~3.7]{CCHKLZ}.

\begin{question}
Does every graph $G$ have an orientation without directed cycles whose throttling number is $M(G)$?
\end{question}

By the search in Section~\ref{sec:programs} this is true for all graphs with at most $8$ vertices. The orientations in
Theorem~\ref{thm:bipartite} and for complete graphs have more in common: all arcs go from the smaller to the larger color in a
coloring with the least possible number of colors. But orientations of this kind are not always the best ones. They are
sufficient for all graphs with at most $7$ vertices, but not for $17$ of the $12346$ graphs with $8$ vertices.

\begin{question}
Which graphs $G$ have a larger throttling number than all their orientations? How large can the quotient $\thr(G)/M(G)$ be?
\end{question}

For $k$ copies of $K_4$ the quotient is at least $(3k+1)/(2k+2)$, which tends to $3/2$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}